\documentclass{amsart}
\usepackage[a4paper,centering,top=2cm,bottom=2cm,left=3cm,right=3cm,heightrounded,marginparwidth=3.5cm,marginparsep=.2cm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}

\DeclareMathOperator{\Spec}{Spec}

\newcommand{\A}{\mathbb A}
\newcommand{\F}{\mathbb F}
\newcommand{\Rpsi}{R\Psi}

\newcommand{\bg}{\bar\eta}
\newcommand{\bs}{\bar s}

\title[Nearby cycles of glued deformation charts]{Nearby cycles of finitely glued deformation charts}
\author[Lucas Duchet-Annez]{Lucas Duchet-Annez}
\thanks{ORCID: \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\subjclass[2020]{Primary 14F20; Secondary 14G17, 14G35}
\keywords{Nearby cycles, closed covers, simplicial cohomology, Frobenius graphs}

\hypersetup{pdftitle={Nearby cycles of finitely glued deformation charts},pdfauthor={Lucas Duchet-Annez}}
\begin{document}
\begin{abstract}
We compute the geometric nearby cycles of a finite gluing of smooth
deformation charts. At a special point the answer is the simplicial
cochain complex of those chart intersections whose generic fibre
approaches the point. In a rectangular family this complex has the
homotopy type of a product of complete bipartite graphs. Four charts
already give nonzero first nearby cycles, although each chart is smooth.
For every finite simplicial complex with a vertex, we construct a
flat affine scheme over the given trait whose nearby-cycle stalk is
the cochain complex of that simplicial complex with trivial inertia.
In characteristic \(p\) the models
apply to finite presentations of shifted Frobenius graphs with
identifications at reduced supersingular loci.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

A smooth chart with an extending lisse coefficient has no higher
nearby cycles. This observation does not determine the nearby cycles
of a space obtained by identifying several such charts along closed
subschemes. A closed intersection can have a special point without
having any generic fibre near that point. The exchange map from the
restriction of the nearby cycles of a chart to the nearby cycles of
the intersection can then be zero.

We study this problem for an explicit family. The individual charts have
coordinates satisfying \(y_i-x_i=t^{e_i}v_i\), with \(t\) the parameter
of a trait and \(e_i>0\). A chart has two labels in each coordinate.
Different first labels are identified only where \(x_i=0\), and
different second labels only where \(y_i=0\). If both labels vary,
the intersection has the equation \(t^{e_i}v_i=0\) in that
coordinate. Thus it contributes to the nearby cycles at a given
special point precisely when \(v_i=0\).

\begin{theorem}\label{thm:intro}
Let \(Y\) be the finite gluing of these charts, constructed in
Section~\ref{sec:models}, and let \(\mathcal L\) be pulled back from a lisse
sheaf of finite free \(\Lambda\)-modules on the common chart, for
\(\Lambda\) a finite coefficient ring of order invertible on the
trait. For a geometric special point \(\bar z\), let \(K_{\bar z}\) be
the simplicial complex on the charts through \(\bar z\) in which a
nonempty set of charts forms a face if, in every coordinate with
\(v_i(\bar z)\ne 0\), its first labels are constant or its second
labels are constant. Then
\[
  (\Rpsi_Y\mathcal L_{\bg})_{\bar z}
    \simeq C^\bullet(K_{\bar z},\Lambda)
                     \otimes_\Lambda\mathcal L_{\bar z}.
\]
In this formula the specialization map is the inclusion of constant
cochains, and inertia acts trivially.
\end{theorem}

For a rectangular family of labels the complex is connected, but its
higher cohomology need not vanish. With two first labels and two
second labels in one active coordinate it is a square. Thus the
degree-zero part is the expected coefficient, but the full complex is
not. Conversely, if only equal first and second labels are allowed,
two charts can contribute two degree-zero copies; specialization is
then the diagonal map.

The proof uses the classical proper and smooth comparisons for nearby
cycles \cite[Expos\'e XIII, Section~2.1]{SGA7}, not a claim that nearby
cycles commute with arbitrary closed restriction. The algebra of
the gluing is an instance of pinching along closed subschemes in the
sense of Ferrand \cite{Ferrand}. The point here is the explicit finite
complex, which is not the nerve of the covering of the special fibre:
that nerve is the whole simplex at a point lying on all the charts.
The realization result in Corollary~\ref{cor:realization} concerns nearby
cycles of an affine, generally nonnormal scheme. It is distinct from
the realization of dual complexes of simple normal crossings
divisors \cite{Kollar}.

\section{The finite model}\label{sec:models}

Let \(S=\Spec R\) be a strictly henselian trait, with uniformizer \(t\),
closed point \(s\) and a geometric generic point \(\bg\) over
\(\eta\). Let \(d\geq 1\) and \(e_1,\ldots,e_d\geq 1\).
We use the \(S\)-scheme
\begin{equation}\label{eq:linear}
  T=\Spec R[x_i,y_i,v_i\mid 1\leq i\leq d]/
                 (y_i-x_i-t^{e_i}v_i\mid 1\leq i\leq d).
\end{equation}
It is smooth over \(S\), being affine space with coordinates \(x_i,v_i\).
We may restrict \(T\) to an affine open. For instance, for a punctured
deformation one restricts to \(T\setminus V(v_1,\ldots,v_d)\), using
the same construction on its affine opens.

Let \(I\) be a nonempty finite set. For \(\alpha\in I\) and
\(1\le i\le d\), write \(a_i(\alpha),b_i(\alpha)\) for its two
labels, drawn from finite sets \(A_i,B_i\). Put \(D_{\alpha\beta}\subset T\)
equal to the closed subscheme imposing
\[
 x_i=0 \ \text{if } a_i(\alpha)\ne a_i(\beta),
 \qquad
 y_i=0 \ \text{if } b_i(\alpha)\ne b_i(\beta).
\]
Write \(T=\Spec B\), and let \(J_{\alpha\beta}\)
be the defining ideal. Define the \(B\)-algebra
\begin{equation}\label{eq:alg}
  A=\left\{(f_\alpha)\in B^{I}:
       f_\alpha-f_\beta\in J_{\alpha\beta}
       \text{ for every }\alpha,\beta\right\},
       \qquad  Y=\Spec A .
\end{equation}
The map \(\pi:Y\to T\) comes from the diagonal inclusion \(B\to A\).

\begin{lemma}\label{lem:glue}
The morphism \(\pi\) is finite and \(Y\) is flat over \(S\). The
projections \(A\to B\) give closed immersions
\(u_\alpha:T\hookrightarrow Y\) whose images cover \(Y\). On geometric
points, \(u_\alpha(w)=u_\beta(w)\) exactly when
\(w\in D_{\alpha\beta}\). For nonempty \(J\subset I\) denote the
scheme-theoretic intersection of these chart images by \(Y_J\).
Over \(T\), its reduction is the reduction of the locus \(D_J\)
obtained by imposing \(x_i=0\) when the first labels on \(J\) are
not constant and \(y_i=0\) when the second labels are not constant.
\end{lemma}

\begin{proof}
The submodule \(A\subset B^I\) is finite since \(B\) is noetherian.
As an \(R\)-module it is torsion-free, hence flat. The projections
are surjective because \(A\) contains the diagonal. The product
\(B^I\) is a finite \(A\)-module, and integrality and injectivity give
the covering assertion.

At a geometric point \(w\) of \(T\), write \(\alpha\sim_w\beta\)
when \(w\in D_{\alpha\beta}\). Equivalently, two vertices have the
same labels in each first slot with \(x_i(w)\ne 0\) and in each
second slot with \(y_i(w)\ne 0\), so this is an equivalence
relation. Over a neighbourhood of \(w\) we may discard all the
\(D_{\alpha\beta}\) not containing \(w\), since there are finitely many.
A tuple of zeros and ones constant on the equivalence classes is
then a local section of \(A\). These sections separate distinct
classes. Within a class, functions in \(A\) have equal values at \(w\)
by definition. This proves the equivalence on points. As \(Y_J\) is
a closed subscheme of any one of its charts, the assertion about
its reduction follows from the asserted geometric support.
\end{proof}

All intersections respect pullback along an étale map to \(T\).
In \eqref{eq:alg} this follows by tensoring the kernel defining
\(A\) by the flat algebra of the étale chart. In particular this
construction can be used étale locally in each slot.

\section{The stalk complex}

We fix a geometric point \(\bar z\) of \(Y_s\) and write \(\bar w\)
for its image in \(T_s\). Denote by \(I_{\bar z}\) the set of charts
through \(\bar z\). A coordinate is called \emph{active} if
\(v_i(\bar w)\ne 0\). We write \(\mathcal F\) for the lisse sheaf
on \(T\) and \(\mathcal L=\pi^*\mathcal F\).
Nearby cycles are taken on the small étale site with respect
to \(\bg\) and the geometric closed point \(\bs\) and, when retained,
with their action of inertia.

\begin{lemma}\label{lem:strata}
For nonempty \(J\subset I_{\bar z}\), if no active coordinate
has both labels nonconstant on \(J\), the specialization map
identifies the stalk of geometric nearby cycles of
\(\mathcal L|_{(Y_J)_{\bg}}\) at \(\bar z\) with
\(\mathcal L_{\bar z}\) in degree zero. Otherwise the stalk is zero.
The identifications are compatible with restriction to a deeper
intersection when it still contributes.
\end{lemma}

\begin{proof}
Nilpotents do not change the calculation, by topological invariance
of the étale site \cite[Tag 04DY]{Stacks}. We therefore work with
the closed scheme \(D_J\) of Lemma~\ref{lem:glue}. In a coordinate where
no equation was imposed the chart is smooth; imposing only
\(x_i=0\) or only \(y_i=0\) still gives a smooth scheme, using
\(y_i=t^{e_i}v_i\) or \(x_i=-t^{e_i}v_i\), respectively.
In a doubly constrained coordinate both positions are zero and
the equation is \(t^{e_i}v_i=0\). Over \(\eta\) this forces
\(v_i=0\). Consequently the schematic closure \(D_J^{\mathrm h}\)
of the generic fibre is obtained by adding \(v_i=0\) in precisely
the doubly constrained coordinates. The assertion follows by
eliminating coordinates: the result, before the affine-open
restriction, is a polynomial algebra over \(R\). In particular
\(D_J^{\mathrm h}\) is smooth over \(S\), with the empty scheme
allowed after restriction.

The closed immersion \(D_J^{\mathrm h}\to D_J\) is proper and an
isomorphism on the generic fibre. Proper base change for nearby
cycles therefore identifies \(\Rpsi_{D_J}\) of the generic
coefficient with the closed pushforward of its nearby cycles on
\(D_J^{\mathrm h}\). Smooth local acyclicity identifies the latter
with the extending closed coefficient in degree zero
\cite[Expos\'e XIII, Section~2.1]{SGA7}. This gives zero at points outside
\(D_J^{\mathrm h}\), and at all other points the identification is
induced by the specialization unit. Functoriality of that unit
under restriction proves the final assertion, including the
claim on inertia.
\end{proof}

\subsection{Closed covers and specialization}

We spell out the passage from Lemma~\ref{lem:strata} to the nearby cycles
of \(Y\). On \(Y_{\bg}\) there is the augmented complex
\begin{equation}\label{eq:closedcover}
 \mathcal L_{\bg}\longrightarrow
 \bigoplus_{\alpha\in I}(u_\alpha)_{\bg,*}
                      \mathcal L|_{(T_\alpha)_{\bg}}
 \longrightarrow
 \bigoplus_{\substack{J\subset I\\ |J|=2}}
             (u_J)_{\bg,*}\mathcal L|_{(Y_J)_{\bg}}
 \longrightarrow\cdots ,
\end{equation}
where \(u_J:Y_J\to Y\) is the inclusion and the arrows are
alternating restrictions for any ordering of \(I\). It is exact:
at a geometric generic-fibre point the stalk is the augmented
cochain complex of the simplex on the nonempty set of charts
containing that point. This is a closed-cover resolution on the
ordinary étale site; it does not assert a closed base change
isomorphism for \(\Rpsi\).

Work with the finite diagram of nonempty intersections in
\eqref{eq:closedcover}, retaining the natural inertia action.
Its alternating total complex computes the generic coefficient by
exactness of the augmentation. Derived nearby cycles followed by
the stalk commute with this finite totalization, since it is built
from finite sums and cones. Proper base
change moves each closed direct image outside \(\Rpsi\).
At \(\bar z\) every term thus obtained is concentrated in degree
zero by Lemma~\ref{lem:strata}. The canonical specialization maps identify
the nonzero terms with \(\mathcal L_{\bar z}\); all transition maps
between contributing terms are identities on this module, before
the alternating signs. More explicitly, form the derived diagram
before totalizing and denote it by \(D\). The natural maps
\[
 D \longleftarrow \tau_{\leq 0}D \longrightarrow H^0(D)[0]
\]
are objectwise quasi-isomorphisms of inertia-equivariant diagrams.
Here truncation is in the complex direction at each intersection.
Both maps remain quasi-isomorphisms after totalization by the finite
filtration by intersection size. Thus the specialization units
identify the entire model with the ordinary unaugmented cochains
with trivial inertia, including the differentials. The augmentation of
\eqref{eq:closedcover} induces the constant cochain map from
\(\mathcal L_{\bar z}\). This proves Theorem~\ref{thm:intro}.

\section{Rectangles and realization}

Assume \(I=\prod_{i=1}^{d}(A_i\times B_i)\), with the indicated
coordinate labels. At \(\bar z\) the vertices \(I_{\bar z}\) are
again a product \(\prod_i (A'_i\times B'_i)\): in a slot whose
position is nonzero only its label at \(\bar z\) is allowed, and
in a slot whose position is zero every label is allowed.
Write \(a_i=|A'_i|\), \(b_i=|B'_i|\). For integers \(a,b\geq 1\),
let \(G_{a,b}\) be the complete bipartite graph on parts of sizes
\(a\) and \(b\).

\begin{proposition}\label{prop:product}
In a rectangular family \(K_{\bar z}\) has the homotopy type of
\(\prod_{i\text{ active}}G_{a_i,b_i}\), with empty product a point.
In particular \(K_{\bar z}\) is connected. The rank polynomial
of its integral cohomology is
\[
  \sum_{j\geq 0}\operatorname{rk}_{\mathbb Z}
       H^j(K_{\bar z},\mathbb Z)\,u^j
    =\prod_{i\text{ active}}\bigl(1+(a_i-1)(b_i-1)u\bigr).
\]
Its integral cohomology is torsion-free.
\end{proposition}

\begin{proof}
For one active coordinate the allowed faces form the union of all
row simplices and all column simplices on \(A'_i\times B'_i\).
A row and a column meet in one vertex, while distinct rows or
distinct columns are disjoint. The nerve lemma identifies the
homotopy type with \(G_{a_i,b_i}\). For an inactive coordinate the
complex is a simplex instead.

For the product, send each nonempty face to the product of its
projections in the one-coordinate complexes. This is an
order-preserving idempotent on the face poset, with each face
contained in its image. Hence it gives a homotopy equivalence of
order complexes with the product face poset. The realization of
the nerve of the latter is the product of the one-coordinate
realizations, proving the homotopy claim. A connected graph
\(G_{a,b}\) has first Betti number \(ab-a-b+1\), and the K\"unneth
formula proves the assertions on integral cohomology.
\end{proof}

\begin{example}\label{ex:square}
Take \(d=1\), \(A_1=B_1=\{0,1\}\) and \(\bar w\) with
\(x_1(\bar w)=y_1(\bar w)=0\), \(v_1(\bar w)=1\). All four charts
meet in the special fibre. A row or column intersection is
smooth over the trait, but an intersection changing both labels
has empty generic fibre near \(\bar w\). Thus the stalk of
\(\Rpsi_Y\Lambda\) is the cochains of a square; both
\(R^0\Psi\Lambda\) and \(R^1\Psi\Lambda\) have stalk \(\Lambda\).
If only the labels \((0,0)\), \((1,1)\) are used, it is the
cochains of two isolated vertices and the specialization map
is diagonal.
\end{example}

\begin{corollary}\label{cor:realization}
For every finite simplicial complex \(K\) with a vertex and every \(S\)
as above there is a flat affine finite-type \(Y/S\) with a finite
closed cover by smooth affine \(S\)-schemes and a geometric special
point \(\bar z\) such that
\[
   (\Rpsi_Y\Lambda)_{\bar z}\simeq C^\bullet(K,\Lambda)
\]
with trivial inertia, compatibly with the constant cochain map.
\end{corollary}

\begin{proof}
Replace \(K\) by its barycentric subdivision, a flag complex;
the replacement preserves cohomology and the constant cochain
map. Write \(I\) for its vertices. For each unordered pair
\(\{\alpha,\beta\}\) which is not an edge, introduce one coordinate.
In this coordinate assign the two distinguished vertices labels
\((0,0)\), \((1,1)\); assign every other vertex \((0,1)\).
Among pairs of vertices only \(\{\alpha,\beta\}\) varies in both
labels. Take one extra coordinate with pairwise distinct first
labels and a constant second label, so that all chart labels are
distinct even if there are no missing edges. Set \(e_i=1\) and
take \(\bar w\) with all \(x_i=y_i=0\) and all \(v_i=1\) on the
special fibre. The vertex set through its image is \(I\).
A subset of vertices contributes precisely when it contains no
missing edge. Since the complex is flag, \(K_{\bar z}\) is
exactly that subdivision. Apply Theorem~\ref{thm:intro}.
\end{proof}

\begin{example}[Dependence on the coefficients]
Suppose that \(2\) is invertible on \(S\). Apply
Corollary~\ref{cor:realization} to a finite triangulation of
\(\mathbb{RP}^2\). The construction of \(Y\) is independent of
\(\Lambda\). The usual cellular cochains of the projective plane
are \(\Lambda\xrightarrow{0}\Lambda\xrightarrow{2}\Lambda\)
in degrees zero through two. Thus the same stalk has higher
cohomology \(\Lambda[2]=\ker(2:\Lambda\to\Lambda)\) in degree one
and \(\Lambda/2\Lambda\) in degree two. Both groups are nonzero
for \(\Lambda=\mathbb F_2\) and vanish for every allowed field of
odd characteristic. This behaviour cannot occur for the rectangular
families of Proposition~\ref{prop:product}, whose integral cohomology
is free.
\end{example}

\section{Shifted Frobenius graphs}\label{sec:frob}

Here is a characteristic-\(p\) source of the linear coordinates.
We state the application for finite local models and make no
assertion about an infinite quotient of the graphs or about
nearby cycles for the arithmetic prime \(p\).

Let \(W/\F_p\) be a smooth separated curve with absolute Frobenius
\(F\). Fix nonnegative integers \(m,n\), set \(k=\max(m,n)\), and let
\(I_{m,n}\) be the ideal of the graph in \(W\times W\) defined by
\[
   F^{k-n}(y)=F^{k-m}(x).
\]
It is a smooth graph since at least one exponent is zero.
Over \(\A^1_{\F_p}\), let \(T_{m,n}\) be the relative spectrum
of the subalgebra
\[
 \mathcal O_{W\times W}[t,I_{m,n}/t^{p^k}]
       \ \subset\ \mathcal O_{W\times W}[t,t^{-1}].
\]
This is the base change of the deformation to the normal cone by
the parameter map \(t\mapsto t^{p^k}\): both constructions are
identified in étale coordinates by the equation that a local
graph parameter is \(t^{p^k}v\). In particular \(T_{m,n}\) is smooth
over the parameter line. In a product of these schemes we may
remove the simultaneous zero of the ratio coordinates, whose
ideal is intrinsic.

\begin{lemma}\label{lem:pure}
For \(r,s\ge 0\), the position map \((F^r,F^s)\) induces a
finite universal homeomorphism
\[
 T_{m,n}\longrightarrow T_{m+r,n+s}
\]
over the parameter line. If \(k'=\max(m+r,n+s)\), the new
ratio coordinates pull back to the \(p^{k'-k}\)-th powers of the
old ones for corresponding local generators.
\end{lemma}

\begin{proof}
The two maps defining the target graph pull back to the maps
defining the source graph followed by a common \(F^{k'-k}\).
The pullback of a diagonal ideal by this common Frobenius on
both factors is the ideal generated by the \(p^{k'-k}\)-th powers
of its generators. It need not be the corresponding ordinary
ideal power. Dividing by \(t^{p^{k'}}\) gives the formula and
constructs the morphism.

To verify the geometric assertion, choose \(q\ge\max(r,s)\)
and follow this morphism with the complementary step
\((q-r,q-s)\). The composite is the relative \(q\)-fold Frobenius
over the parameter line: the target has indices \((m+q,n+q)\),
which amounts to base change of \(T_{m,n}\) by Frobenius on the
parameter line, and the formulas on positions and ratios are
exactly relative Frobenius. Starting at the second space, the
complementary step followed by \((r,s)\) is likewise relative
Frobenius. Relative Frobenius for finite-type schemes over
\(\F_p[t]\) is a finite universal homeomorphism. The first map
is finite by the graph factorization into the base change of
the finite composite, since the following map is separated.
The two composite bijections on points over any algebraically
closed field show that the complementary map is injective and
surjective on those points, and hence so is the first map.
Finiteness and this geometric-point criterion give the result.
\end{proof}

Let \(\Sigma\subset W\) be a reduced finite closed subscheme
on which \(F^2\) is the identity. Fix a finite family of tuples
\((m_i,n_i)_{i=1}^{d}\) whose parities are fixed separately in
every slot. On the chart with these indices impose the
following finite identification rule: one may change \(m_i\)
by an even integer over \(x_i\in\Sigma\) and \(n_i\) by an even
integer over \(y_i\in\Sigma\). Identifications are read after a
common Frobenius comparison. More explicitly, choose
\(M\ge\max_i(m_i,n_i)\) for the entire family and send each
chart to the product of \(T_{M,M}\) by the steps
\((M-m_i,M-n_i)\). By Lemma~\ref{lem:pure} this replaces the individual
charts by étale-equivalent ones. The closed relations in the common
comparison are exactly coincidence of positions, together with
\(x_i\in\Sigma\) for varying first indices and \(y_i\in\Sigma\)
for varying second indices. Equality on the specified positions
is consistent with \(F^2|_\Sigma=1\); no equality on an
infinitesimal thickening of \(\Sigma\) is used.

The common graph is the ordinary diagonal, with collision
rate \(e_i=p^M\). At a geometric point of this graph take an
étale parameter on \(W\) in each slot. Near a point of \(\Sigma\)
the parameter may be chosen to vanish there, after an étale base
extension and restriction excluding the other points of \(\Sigma\);
the two positions use the same parameter. Near a point off
\(\Sigma\) discard the corresponding closed relations. On a
neighbourhood of the diagonal the coordinate differences
generate its ideal, by separated étaleness. Thus the finite
pinching of the common charts is étale locally precisely
\eqref{eq:linear}--\eqref{eq:alg}, with labels \(m_i,n_i\).
This gives a finite scheme model for the comparison and an actual
nearby-cycle calculation on it. If the high index is increased
from \(M\) to \(M'\), the normal coordinates are raised to
\(p^{M'-M}\)-th powers. This preserves activity of each slot,
all the admitted faces, and the cochain maps for pulled-back
coefficients.

\begin{example}[Supersingular comparisons]
Take a fine full-level modular curve \(W=Y(N)_{\F_p}\) with
\(N\geq 3\), \(p\equiv 1\pmod N\), and a choice of primitive
\(N\)-th root of unity for the pairing on the level. Let \(\Sigma\)
be its reduced supersingular locus. The two characteristic-\(p\) branches of the degree-\(p\)
isogeny correspondence give the Frobenius graph and its transpose:
relative Frobenius gives the forward arrow and its dual gives the
reverse arrow, with the original level recovered by \([p]=1\) on
\(E[N]\). For the modular description, see \cite[Chap.~V]{DR} and
\cite[Chap.~13]{KM}. The restriction \(F^2|_{\Sigma}=1\) follows
directly on geometric points. For a supersingular \(E\), the
map \([p]\) is purely inseparable of degree \(p^2\), and factors
as the two-fold relative Frobenius followed by an isomorphism
\(E^{(p^2)}\simeq E\). This carries the transported full level
back to the original level since \([p]\) acts as the identity on
\(E[N]\). The equality on geometric points gives equality on
the reduced finite locus.

Use the indices \(\{0,2\}\times\{0,2\}\) in one slot.
At a supersingular diagonal point and a nonzero normal
direction the four charts in the finite presentation give
Example~\ref{ex:square}. This also works with a lisse coefficient on
the common chart rather than constant coefficients. The
calculation is about the indicated finite pinching model over
the collision parameter \(t\); it does not identify this model
with the modular curve with its usual trait over \(\mathbb Z_p\).
\end{example}

\end{document}